\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={A new proof of the Hall polynomial conjecture},
  pdfauthor={Qiyue Tang},
  pdfsubject={Hall polynomials for representation-finite algebras},
  pdfkeywords={Hall polynomials, Auslander algebras, nilpotent representations}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\topm}{top}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\add}{add}
\newcommand{\shom}{\underline{\Hom}}
\newcommand{\cdual}{D_k}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\bvec}[1]{\mathbf{#1}}
\newcommand{\gb}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\title[A new proof of the Hall polynomial conjecture]
{A new proof of the Hall polynomial conjecture}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 30, 2026}
\begin{document}
\begin{abstract}
We give a new proof of Ringel's 1992 conjecture on the existence of
Hall polynomials for finite-dimensional representation-finite algebras
over finite fields.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Hall's algebra of partitions \cite{Hall59} provides the classical example
of polynomial dependence in extension counting. For finite abelian
\(p\)-groups of prescribed partition types, the numbers of subgroups of
prescribed type with prescribed quotient type are given by polynomials in \(p\) with integer
coefficients. The resulting algebra and its connection with symmetric
functions are developed in \cite{Macdonald}.

Ringel introduced Hall algebras for finitary rings and established the
existence of Hall polynomials for representation-directed algebras
\cite{RingelHall}. His treatment of representation-finite hereditary
algebras \cite{RingelHP} relates these polynomials to the corresponding
finite root systems. After twisting Hall multiplication by the Euler
form, the generic Hall algebra gives the positive part of the associated
quantized enveloping algebra \cite{RingelQG}. Green's comultiplication
formula \cite{Green} extended this connection to the composition algebras
of hereditary algebras. When Hall polynomials exist, specialization at
one gives a Lie algebra on the indecomposable classes; over \(\Q\), the
degenerate Hall algebra is its universal enveloping algebra
\cite{Ringel92}. Riedtmann \cite{Riedtmann}
developed a corresponding construction using Euler characteristics.

Let \(k=\F_q\) be a finite field and let \(A\) be a finite-dimensional
\(k\)-algebra. By an \(A\)-module we mean a finite-dimensional right
\(A\)-module. For \(A\)-modules \(M,N,L\), the Hall number is
\[
 F^L_{M,N}(k)
 =\bigl|\{U\subseteq L: U\simeq N,\ L/U\simeq M\}\bigr|,
\]
where \(U\) ranges over \(A\)-submodules of \(L\). The first lower index denotes the quotient and the second the
submodule. For a finite extension \(K/k\), write
\(A_K=A\otimes_kK\) and \(X_K=X\otimes_kK\). Following
\cite[\S3]{Ringel92}, call \(K/k\) \emph{\(A\)-conservative} if
\[
 \bigl(\End_A(X)/\rad\End_A(X)\bigr)\otimes_kK
 \quad\text{is a field}
\]
for every indecomposable \(A\)-module \(X\). Equivalently, every such
\(X_K\) remains indecomposable. If \(A\) is representation-finite,
there are infinitely many conservative finite extensions. In
\cite[\S3]{Ringel92}, Ringel conjectured that every representation-finite
algebra has Hall polynomials in \(\Z[T]\), valid on all these extensions.

Subsequent work treated several classes of algebras with relations.
Guo \cite{Guo} proved polynomiality for cyclic serial algebras.
Guo and Peng \cite{GuoPeng} studied Hall polynomials in connection with
universal PBW bases, and Peng \cite{Peng} obtained Hall polynomials
for representation-finite trivial extension algebras when one end term
is indecomposable.
Existence results for Nakayama algebras and representation-finite
repetitive cluster-tilted algebras were obtained in
\cite{NasrNakayama,Fu}, respectively. Nasr-Isfahani
\cite{NasrComposition} also gave a criterion using dimension vectors
and vanishing Hall numbers, with applications to representation-finite
simply connected algebras and to algebras whose module categories have
no short cycles.

For affine quivers, the variation of regular modules with the ground
field requires suitable parameters. Hubery \cite{Hubery} used Green's
formula to obtain rational Hall polynomials for sums over Bongartz--Dudek
decomposition classes, together with new proofs in the Dynkin and cyclic
cases. Deng and Ruan \cite{DengRuan} constructed Hall polynomials for
decomposition sequences on domestic weighted projective lines and
transferred them to tame quivers through derived equivalences. In
particular, \cite[Corollary 6.8]{DengRuan} gives, for any fixed three
modules over the path algebra \(kQ\) of an acyclic tame quiver \(Q\), a polynomial
in \(\Z[T]\) valid over every finite
extension conservative relative to those modules. Here conservativity
requires the indecomposable summands of the three modules to remain
indecomposable. Deng and Han \cite{DengHan} subsequently established
Hall polynomials for decomposition sequences of tame quivers with
automorphism, thereby including nonsplit tame hereditary algebras over
finite fields.

We prove the following theorem.

\begin{theorem}\label{thm:main}
Let \(A\) be a finite-dimensional representation-finite algebra over a
finite field \(k\). For every three finite-dimensional right
\(A\)-modules \(M,N,L\), there is a unique polynomial
\(\phi^L_{M,N}(T)\in\Z[T]\) such that
\[
 F^{L_K}_{M_K,N_K}(K)=\phi^L_{M,N}(|K|)
\]
for every \(A\)-conservative finite extension \(K/k\).
\end{theorem}

The counting statement underlying the proof is
Theorem~\ref{thm:counting}. It concerns nilpotent representations of a
species equipped with a partial translation and paired quadratic
relations, with balanced terms of higher degree. On fixed vertex spaces,
we count representations with prescribed top and socle ranks
simultaneously. Marking a semisimple submodule and a semisimple quotient
gives a decomposition into four blocks. For each relation, a single
unipotent operator on a boundary space controls both the core block and
the three remaining relation blocks. The remaining equations reduce to
pairs of linear maps with zero product. The resulting incidence counts
involve cores of smaller total rank. A M\"obius identity for nonzero
socles supplies the unmarked count, and Gaussian inversion recovers the
joint top and socle strata.

There are geometric precedents for several ingredients of this argument.
Bozec, Schiffmann and Vasserot \cite{BSV} use Kac polynomials, framing
and Grassmannian inversion to count nilpotent quiver varieties in
sufficiently large characteristic.
Mozgovoy \cite{Mozgovoy} obtains motivic formulas over \(\mathbb C\) for smooth
framed translation quiver varieties by dimensional reduction and localization.
The recursion retains the joint top and socle data for partial
translation species, including nonsplit vertex fields and higher
relation terms. The earlier preprint \cite{Tang} treats the same Hall
polynomial existence problem through defect masses, string and band
calculations, quadratic-character sums, and reductions for nonstandard
algebras. The present proof performs the counting directly with the
species relations, including their higher terms.

To apply the recursion, we construct the completed species presentation
of the Auslander algebra of \(A\). Its quadratic relations are supplied
by the Auslander--Reiten pairings \cite{ARS,CLMT}. Auslander--Reiten
duality \cite{ARS,LZ} then identifies extension classes with maps from a
projective module to an injective module over the stable Auslander
algebra. The image dimension vector records the contravariant defect;
together with the Hom dimensions at projective indecomposables it
determines the middle term.
The joint top and socle counts give polynomials for maps with that image
vector. Riedtmann's formula \cite{Riedtmann,Hubery}, the automorphism
polynomials and division by monic polynomials yield the required Hall
polynomials in \(\Z[T]\).

Section~\ref{sec:elementary} records the subspace and matrix counts.
The species and their nilpotent representations are introduced in
Section~\ref{sec:species}. Sections~\ref{sec:fibres}
and~\ref{sec:recursion} establish the incidence formulas and the
recursion. Section~\ref{alg:section} constructs the Auslander
presentation, and Section~\ref{hall:section} proves
Theorem~\ref{thm:main}.

\section{Subspace and matrix counts}\label{sec:elementary}

All representations and vertex spaces considered below are finite dimensional.
Vector inequalities are componentwise, and products over empty sets have
value one. For integers $n,r$, the Gaussian polynomial
$\gb nr T$ is zero unless $0\leq r\leq n$. For $n\geq0$ it is defined by
\[
\gb n0T=\gb nnT=1,\qquad
\gb nrT=\gb{n-1}rT+T^{n-r}\gb{n-1}{r-1}T
\quad(0<r<n).
\]
At a prime power $Q$, it counts the $r$-dimensional subspaces of $\F_Q^n$.
Indeed, relative to a fixed hyperplane, such a subspace is either contained
in the hyperplane or meets it in dimension $r-1$. For each intersection of
dimension $r-1$, the second possibility has $Q^{n-r}$ choices. This gives
the displayed recurrence. Put
\begin{equation}\label{eq:GL}
\mathcal G_r(T)=\prod_{h=0}^{r-1}(T^r-T^h),\qquad \mathcal G_0(T)=1.
\end{equation}
Successively choosing independent columns shows that
$\mathcal G_r(Q)=|\GL_r(\F_Q)|$.

\begin{lemma}\label{lem:gaussian}
For $n\geq0$,
\begin{equation}\label{eq:qbinomial}
\sum_{r=0}^n(-1)^rT^{\binom r2}\gb nrT
=\prod_{h=0}^{n-1}(1-T^h).
\end{equation}
If $h_u=\sum_{s=u}^n\gb suT\,r_s$ in a $\Z[T]$-module, then
\begin{equation}\label{eq:gaussian-inverse}
r_s=\sum_{u=s}^n(-1)^{u-s}T^{\binom{u-s}{2}}\gb usT\,h_u.
\end{equation}
\end{lemma}
\begin{proof}
Induction using the Gaussian recurrence gives
\[
\prod_{h=0}^{n-1}(1+xT^h)
=\sum_{r=0}^nT^{\binom r2}\gb nrT x^r.
\]
Setting $x=-1$ proves \eqref{eq:qbinomial}. The flag-counting identity
\[
\gb vuT\gb usT=\gb vsT\gb{v-s}{u-s}T
\]
follows by counting pairs of nested subspaces over each finite field, hence
is a polynomial identity. On substituting the expression for $h_u$ into
the right-hand side of \eqref{eq:gaussian-inverse}, the coefficient of $r_v$
is
\[
\gb vsT\sum_{w=0}^{v-s}(-1)^wT^{\binom w2}\gb{v-s}wT.
\]
It is one when $v=s$ and zero when $v>s$, by
\eqref{eq:qbinomial}.
\end{proof}

\begin{lemma}\label{lem:zero-product}
Let $e,a,d$ be nonnegative integers. The number of pairs of linear maps
$x:\F_Q^d\to\F_Q^e$ and $y:\F_Q^e\to\F_Q^a$ satisfying $yx=0$ is
$Z(e,a,d;Q)$, where
\begin{equation}\label{eq:zero-product}
Z(e,a,d;T)=\sum_{r=0}^{\min(e,d)}
\gb erT\gb drT\mathcal G_r(T)T^{a(e-r)}\in\Z[T].
\end{equation}
\end{lemma}
\begin{proof}
If $\rk x=r$, choose its image, its kernel, and an isomorphism from the
quotient by the kernel to the image. The number of choices is
$\gb erQ\gb drQ\mathcal G_r(Q)$. The map $y$ factors through
$\F_Q^e/\im x$ and has $Q^{a(e-r)}$ choices. Summing over $r$ proves the
formula.
\end{proof}

\section{Nilpotent representations with paired relations}\label{sec:species}

Fix a finite field $k=\F_q$ and a finite set $I$. For each $i\in I$, let
$F_i/k$ be a finite field extension of degree $\delta_i$, and set
$S=\prod_{i\in I}F_i$. Write $e_i$ for the corresponding idempotents.
Let $B$ be a finite-dimensional $S$-bimodule and put $B_{ji}=e_jBe_i$.
Thus $B_{ji}$ is a left $F_j$, right $F_i$ bimodule. The tensor algebra and
its arrow ideal are
\[
T_S(B)=\bigoplus_{m\geq0}B^{\otimes_S m},\qquad
J=\bigoplus_{m\geq1}B^{\otimes_S m},
\]
where $B^{\otimes_S0}=S$. Its $J$-adic completion is denoted by
$\widehat T_S(B)$; its closed arrow ideal is also denoted by $J$.
We use $J$ for the image of this ideal in each completed quotient as well.
Products of arrows are written in composition order:
in a product $ba$, the arrow $a$ acts first.

Choose a subset $\mathcal T\subseteq I$, an injection
$\tau:\mathcal T\to I$, and $k$-algebra isomorphisms
\[
\theta_j:F_j\longrightarrow F_{\tau j}\qquad(j\in\mathcal T).
\]
For each $j\in\mathcal T$ and $i\in I$, assume that a bimodule
isomorphism
\begin{equation}\label{eq:paired}
B_{i,\tau j}\simeq B_{ji}^{\vee},\qquad
B_{ji}^{\vee}=\Hom_{\text{right }F_i}(B_{ji},F_i)
\end{equation}
has been chosen. The left $F_i$ action on the dual is multiplication on
values, and its right $F_j$ action is
$(\varphi z)(b)=\varphi(zb)$. The right $F_{\tau j}$ action on the left
side of \eqref{eq:paired} is transported by $\theta_j$.
These isomorphisms pair all arrows entering $j$ with all arrows leaving
$\tau j$.

Choose a right $F_i$ basis $(b_{i\ell})_\ell$ of $B_{ji}$. Regard the
dual basis $(b^*_{i\ell})_\ell$ as elements of $B_{i,\tau j}$ using
\eqref{eq:paired}. The coevaluation tensor
\begin{equation}\label{eq:coevaluation}
\gamma_j=\sum_{i,\ell}b_{i\ell}b^*_{i\ell}
\in e_j(B\otimes_S B)e_{\tau j}
\end{equation}
is independent of these bases. Its outer scalar actions satisfy
$z\gamma_j=\gamma_j\theta_j(z)$ for $z\in F_j$; this is the usual
identity expressing the identity endomorphism in a basis and its dual.
Suppose that relations have been specified in the form
\begin{equation}\label{eq:relations}
\rho_j=\gamma_j+\rho_{j,\geq3},\qquad
\rho_{j,\geq3}\in e_jJ^3e_{\tau j},\qquad
z\rho_j=\rho_j\theta_j(z)\quad(z\in F_j).
\end{equation}
The higher terms may be formal series. Define
\begin{equation}\label{eq:completed-species}
\mathscr B=\widehat T_S(B)/\overline{(\rho_j:j\in\mathcal T)},
\end{equation}
where the bar denotes closure in the $J$-adic topology.

A left representation $V$ is called \emph{arrow-nilpotent} if $J^mV=0$
for some $m$. For such a representation put
\[
\topm V=V/JV,\qquad \soc V=\{v\in V:Jv=0\}.
\]
These are the top and socle in the category of arrow-nilpotent
representations. If $\dim_kV=N$ and $V$ is arrow-nilpotent, then
$J^NV=0$: every nonzero consecutive term in the chain
$V\supseteq JV\supseteq J^2V\supseteq\cdots$ strictly decreases dimension.
Indeed, an equality would propagate to all later terms. Relations on
fixed-dimensional nilpotent representations can therefore be evaluated
after a finite truncation.

For a finite extension $K/k$ such that all $F_{i,K}=F_i\otimes_kK$ are
fields, write $Q=|K|$ and $Q_i=Q^{\delta_i}$. On the fixed spaces
$V_i=F_{i,K}^{n_i}$, a representation consists of the $F_{j,K}$-linear maps
\[
B_{ji,K}\otimes_{F_{i,K}}V_i\longrightarrow V_j,
\qquad B_{ji,K}=B_{ji}\otimes_kK,
\]
satisfying the relations. The notation $\theta_j$ also denotes the
base-changed isomorphism $F_{j,K}\to F_{\tau j,K}$.
For vectors $\bvec n,\bvec p,\bvec s$ of
nonnegative integers, let
\[
R_{\bvec n}^{\bvec p,\bvec s}(Q)
\]
be the number of these matrix representations that are arrow-nilpotent
and have top ranks $\bvec p$ and socle ranks $\bvec s$ over the respective
fields $F_{i,K}$. These are counts on fixed vertex spaces. The nilpotence
bound over $K$ is $\dim_KV=\sum_i\delta_i n_i$, independent of the
extension degree.

\begin{theorem}\label{thm:counting}
For the data \eqref{eq:paired}--\eqref{eq:completed-species} and each
$\bvec n,\bvec p,\bvec s$, there is a polynomial
$R_{\bvec n}^{\bvec p,\bvec s}(T)\in\Z[T]$ whose value at $Q=|K|$ is
the above count for every finite extension $K/k$ for which all $F_{i,K}$
are fields. These polynomials are obtained by induction on
$|\bvec n|=\sum_i n_i$ from the formulas in Section~\ref{sec:recursion}.
\end{theorem}

\section{The incidence fibres}\label{sec:fibres}

\subsection{Marking the socle and the top}

For $0\leq\bvec u,\bvec v\leq\bvec n$, define
\begin{equation}\label{eq:moments}
H_{\bvec u,\bvec v}(\bvec n;Q)
=\sum_{\bvec p,\bvec s}R_{\bvec n}^{\bvec p,\bvec s}(Q)
\prod_{i\in I}\gb{s_i}{u_i}{Q_i}\gb{p_i}{v_i}{Q_i}.
\end{equation}
This counts triples $(X,U,W)$ consisting of a matrix representation $X$
and graded subspaces satisfying
\[
U\subseteq\soc X,\qquad \rad X\subseteq W,\qquad
\dim_{F_{i,K}}U_i=u_i,\qquad
\dim_{F_{i,K}}(V_i/W_i)=v_i.
\]
Here $\rad X=JX$. The conditions say that every arrow annihilates $U$
and has image in $W$.

Put $a_i=\dim_{F_{i,K}}(U_i\cap W_i)$. For each fixed pair $(U,W)$,
choose one decomposition
\begin{equation}\label{eq:decomposition}
V=A_0\oplus B_0\oplus C\oplus D_0,\qquad
U=A_0\oplus B_0,\qquad W=A_0\oplus C.
\end{equation}
The four rank vectors are
\begin{equation}\label{eq:dimensions}
\bvec a,\qquad \bvec b=\bvec u-\bvec a,\qquad
\bvec c=\bvec n-\bvec v-\bvec a,\qquad
\bvec d=\bvec v-\bvec u+\bvec a.
\end{equation}
Call $\bvec a$ feasible when these four vectors are nonnegative.

\begin{lemma}\label{lem:markers}
The number of pairs $(U,W)$ with intersection ranks $\bvec a$ is
\begin{equation}\label{eq:marker-count}
\mathcal P_{\bvec a}(Q)=
\prod_{i\in I}\gb{n_i}{u_i}{Q_i}\gb{u_i}{a_i}{Q_i}
\gb{n_i-u_i}{c_i}{Q_i}Q_i^{(u_i-a_i)c_i}.
\end{equation}
\end{lemma}
\begin{proof}
At vertex $i$, choose $U_i$, the subspace $A_{0,i}\subseteq U_i$,
and the image of $W_i$ in $V_i/U_i$. The latter has dimension $c_i$.
Relative to one chosen lift, all possible $W_i/A_{0,i}$ are graphs of
maps from that image to $U_i/A_{0,i}$. There are
$Q_i^{(u_i-a_i)c_i}$ such maps. Choices at different vertices are
independent, giving the formula. A single choice of complements for each
pair gives \eqref{eq:decomposition}; a change of complements induces a
bijection on the arrow matrices.
\end{proof}

In the order \eqref{eq:decomposition}, each arrow has the block form
\begin{equation}\label{eq:block-matrix}
\begin{pmatrix}
0&0&\beta&\gamma\\
0&0&0&0\\
0&0&C&\alpha\\
0&0&0&0
\end{pmatrix}.
\end{equation}
The $C$ blocks define a representation on the core $C$. The other
possibly nonzero blocks map from $D_0$ to $C$, from $C$ to $A_0$, and
from $D_0$ to $A_0$. The representation $X$ is arrow-nilpotent if and
only if its core is. One implication follows by passage to a subquotient.
For the other, a nonzero path can enter the core once from $D_0$ and
leave it once for $A_0$. Thus $J^mC=0$ implies $J^{m+2}X=0$.

\subsection{The two boundary spaces}

Fix a core representation with ranks $\bvec c$, top ranks $\bvec p$,
and socle ranks $\bvec s$. In the next calculations all arrow bimodules
are extended to $K$. For every $j\in I$ set
\begin{equation}\label{eq:Hspace}
\mathcal H_j=\bigoplus_iB_{ji,K}\otimes_{F_{i,K}}C_i,
\qquad h_j=\sum_i m_{ji}c_i,
\qquad m_{ji}=\dim_{F_j}B_{ji}.
\end{equation}
The core arrows give an $F_{j,K}$-linear map
$g_j:\mathcal H_j\to C_j$. Its image is $(JC)_j$, so
\begin{equation}\label{eq:rank-g}
\rk g_j=c_j-p_j.
\end{equation}
For $j\in\mathcal T$, write $t=\tau j$ and view $C_t$ as an
$F_{j,K}$-space by $zv=\theta_j(z)v$. Define
\begin{equation}\label{eq:fmap}
f_j:C_t\longrightarrow\mathcal H_j,
\qquad f_j(v)=\sum_{i,\ell}b_{i\ell}\otimes C(b^*_{i\ell})v.
\end{equation}
The basis-dual-basis identity shows that $f_j$ is $F_{j,K}$-linear.
Since the $b_{i\ell}$ are right bases, its kernel is the common kernel
of all $C(b^*_{i\ell})$. The dual basis elements span all arrows leaving
$t$, by \eqref{eq:paired}. Consequently
\begin{equation}\label{eq:rank-f}
\ker f_j=(\soc C)_t,\qquad \rk f_j=c_t-s_t.
\end{equation}

All $\beta$ blocks with target $j$ constitute the space
\begin{equation}\label{eq:beta-space}
\Hom_{F_{j,K}}(\mathcal H_j,A_{0,j}).
\end{equation}
All $\alpha$ blocks with source $t=\tau j$ constitute the space
\begin{equation}\label{eq:alpha-space}
\bigoplus_i\Hom_{F_{i,K}}
 (B_{it,K}\otimes_{F_{t,K}}D_{0,t},C_i)
\simeq\Hom_{F_{j,K}}(D_{0,t},\mathcal H_j).
\end{equation}
Here too the scalar structure on $D_{0,t}$ is transported by $\theta_j$.
The isomorphism sends a family of arrow blocks to
\[
v\longmapsto\sum_{i,\ell}
b_{i\ell}\otimes\alpha(b^*_{i\ell}\otimes v).
\]
To describe its inverse, let $u_i:D_{0,t}\to
B_{ji,K}\otimes_{F_{i,K}}C_i$ be the $i$th component of an
$F_{j,K}$-linear map $u$. For $\varphi\in B_{ji,K}^{\vee}$, set
\[
\alpha(\varphi\otimes v)=(\varphi\otimes1)u_i(v).
\]
This is balanced over $F_{t,K}$: if $z\in F_{j,K}$, then the dual
action gives
\[
((\varphi z)\otimes1)u_i(v)
=(\varphi\otimes1)u_i(\theta_j(z)v).
\]
The two displayed constructions are inverse by the dual-basis identities.

\subsection{Higher relations}

\begin{lemma}\label{lem:deformation}
For each fixed nilpotent core $C$ and $j\in\mathcal T$ there is an
invertible $F_{j,K}$-linear map
$K_j(C)=1+N_j(C)$ on $\mathcal H_j$ such that the four blocks of the
relation $\rho_j$ are
\begin{equation}\label{eq:four-relations}
g_jK_jf_j,\qquad \beta_jK_jf_j,\qquad
g_jK_j\alpha_j,\qquad \beta_jK_j\alpha_j.
\end{equation}
The first is the core block; the other three have targets and sources
$C_t\to A_{0,j}$, $D_{0,t}\to C_j$, and $D_{0,t}\to A_{0,j}$,
respectively. The map $N_j$ strictly raises the filtration
\begin{equation}\label{eq:filtration}
\mathcal F^r\mathcal H_j=
\bigoplus_iB_{ji,K}\otimes_{F_{i,K}}(J^rC)_i.
\end{equation}
\end{lemma}
\begin{proof}
Each homogeneous higher relation term can be grouped by its last arrow,
its positive-length middle path, and its first arrow. For fixed middle
endpoints $i,\ell$, the corresponding space is
\[
B_{ji,K}\otimes_{F_{i,K}}W_{i\ell,K}
\otimes_{F_{\ell,K}}B_{\ell t,K},
\]
where $W_{i\ell,K}$ consists of positive-length paths from $\ell$ to $i$.
Use \eqref{eq:paired} to replace the last factor by
$B_{j\ell,K}^{\vee}$. The elementary tensor-Hom isomorphism
\[
U\otimes_{F_{\ell,K}}B_{j\ell,K}^{\vee}
\longrightarrow\Hom_{\text{right }F_{\ell,K}}(B_{j\ell,K},U),
\quad u\otimes\varphi\longmapsto(b\mapsto u\varphi(b)),
\]
with $U=B_{ji,K}\otimes_{F_{i,K}}W_{i\ell,K}$, then contracts the
first-arrow factor. If a whole relation component is written
$r=\sum_\nu u_\nu\otimes\varphi_\nu$, the resulting map is
$\Phi_r(b)=\sum_\nu u_\nu\varphi_\nu(b)$. The equality
$zr=r\theta_j(z)$ becomes
\[
\Phi_r(zb)=z\Phi_r(b)\qquad(z\in F_{j,K}).
\]
Thus the sum associated to the relation is $F_{j,K}$-linear.
Evaluating the middle paths
on $C$ therefore gives an $F_{j,K}$-linear endomorphism $N_j$ of
$\mathcal H_j$. The quadratic coevaluation gives its identity term.

More explicitly, a tensor $b\otimes w\otimes\varphi$ contributes to
$N_j$ the map
\[
b'\otimes v\longmapsto
b\otimes C(w)\bigl(\varphi(b')v\bigr).
\]
The path $w$ has positive length. Vertex scalars preserve the subspaces
$J^rC$, and hence this formula sends $\mathcal F^r$ into
$\mathcal F^{r+1}$. Set $\nu=\max(1,\sum_i\delta_i c_i)$.
Then $J^\nu C=0$, so $N_j^\nu=0$ and
\begin{equation}\label{eq:K-inverse}
K_j^{-1}=\sum_{h=0}^{\nu-1}(-N_j)^h.
\end{equation}
Middle paths of length at least $\nu$ act by zero. Thus only relation
terms of total degree at most $\nu+1$ enter the construction, including
when the relations are formal series.

It remains to identify all four blocks. For a composable word of length
$r\geq2$ with arrow matrices $X_r\cdots X_1$ of the form
\eqref{eq:block-matrix}, its four potentially nonzero blocks are
\[
\begin{array}{ll}
C_r\cdots C_1,&\beta_rC_{r-1}\cdots C_1,\\[2pt]
C_r\cdots C_2\alpha_1,&
\beta_rC_{r-1}\cdots C_2\alpha_1.
\end{array}
\]
For $r=2$ the middle product in the last expression is the identity.
A $\gamma$ block cannot occur in a product of length at least two.
Applying the tensor contraction above to each of these expressions
replaces the first and last core arrows by $f_j$ and $g_j$, or by the
corresponding boundary blocks. Write $N_{b,w,\varphi}$ for the contribution
of a tensor $b\otimes w\otimes\varphi$ displayed above. The dual-basis
identities give
\[
\begin{aligned}
g_jN_{b,w,\varphi}f_j&=C(b)C(w)C(\varphi),\\
\beta_jN_{b,w,\varphi}f_j&=\beta(b)C(w)C(\varphi),\\
g_jN_{b,w,\varphi}\alpha_j&=C(b)C(w)\alpha(\varphi),\\
\beta_jN_{b,w,\varphi}\alpha_j&=\beta(b)C(w)\alpha(\varphi).
\end{aligned}
\]
Here $C(b),\beta(b),C(\varphi),\alpha(\varphi)$ are the corresponding
arrow blocks. Summing over the relation gives precisely
\eqref{eq:four-relations}, with the same $K_j$ in every block.
\end{proof}

\subsection{Counting each fibre}

The fixed core satisfies $g_jK_jf_j=0$. Make the invertible change of
boundary coordinates
$\widehat\beta_j=\beta_jK_j$ and put
$\widehat g_j=g_jK_j$. The remaining equations are
\begin{equation}\label{eq:boundary-equations}
\widehat\beta_jf_j=0,\qquad
\widehat g_j\alpha_j=0,\qquad
\widehat\beta_j\alpha_j=0.
\end{equation}
The space
\begin{equation}\label{eq:residual-space}
\mathcal E_j=\ker\widehat g_j/\im f_j
\end{equation}
is defined, and its dimension over $F_{j,K}$ is
\begin{equation}\label{eq:residual-dimension}
\varepsilon_j=h_j-c_j-c_{\tau j}+p_j+s_{\tau j}.
\end{equation}
This follows from \eqref{eq:rank-g}, \eqref{eq:rank-f}, and the
invertibility of $K_j$. In particular, every nonempty core stratum has
$\varepsilon_j\geq0$.

The first two equations in \eqref{eq:boundary-equations} induce maps
\[
x_j:D_{0,\tau j}\longrightarrow\mathcal E_j,\qquad
y_j:\mathcal E_j\longrightarrow A_{0,j}.
\]
The third equation is $y_jx_j=0$. Given $x_j,y_j$, the map $x_j$ has
$Q_j^{d_{\tau j}(c_{\tau j}-s_{\tau j})}$ lifts into
$\ker\widehat g_j$. The map $y_j$ first defines a unique map on this
kernel vanishing on $\im f_j$ and then has
$Q_j^{a_j(c_j-p_j)}$ extensions to $\mathcal H_j$. Every such lift and
extension satisfies the three equations. Lemma~\ref{lem:zero-product}
therefore gives the paired fibre factor
\begin{equation}\label{eq:paired-fibre}
Q_j^{a_j(c_j-p_j)+d_{\tau j}(c_{\tau j}-s_{\tau j})}
Z(\varepsilon_j,a_j,d_{\tau j};Q_j).
\end{equation}

Different $j$ use disjoint $\beta$ groups, since these are grouped by
target. They also use disjoint $\alpha$ groups, since the sources are
$\tau j$ and $\tau$ is injective. The $\alpha$ and $\beta$ blocks of
one arrow occupy different matrix positions. Thus the factors
\eqref{eq:paired-fibre} multiply independently.

For the remaining blocks, put $\ell_{ji}=\dim_kB_{ji}=\delta_jm_{ji}$.
Every $\gamma$ block is free. A $\beta$ group with $j\notin\mathcal T$
is free, as is an $\alpha$ group with source outside $\tau(\mathcal T)$.
Including these factors, define
\begin{align}\label{eq:lambda}
\lambda={}&\sum_{i,j}\ell_{ji}d_i a_j\notag\\
&+\sum_{j\in\mathcal T}\delta_j
 \bigl(a_j(c_j-p_j)+d_{\tau j}(c_{\tau j}-s_{\tau j})\bigr)\notag\\
&+\sum_{j\notin\mathcal T}\delta_j a_jh_j
 +\sum_{i\notin\tau(\mathcal T)}\sum_j\ell_{ji}d_i c_j.
\end{align}
Each summand counts free choices of linear maps. The first line follows
from
\[
\dim_K\Hom_{F_{j,K}}(B_{ji,K}\otimes_{F_{i,K}}D_{0,i},A_{0,j})
=\ell_{ji}d_i a_j.
\]
The last line gives the unpaired boundary blocks.

\section{The counting recursion}\label{sec:recursion}

Combining Lemma~\ref{lem:markers} with the fibre calculation yields
\begin{equation}\label{eq:recursion}
H_{\bvec u,\bvec v}(\bvec n;Q)
=\sum_{\bvec a\ \mathrm{feasible}}\mathcal P_{\bvec a}(Q)
\sum_{\bvec p,\bvec s}
R_{\bvec c}^{\bvec p,\bvec s}(Q)Q^{\lambda}
\prod_{j\in\mathcal T}
Z(\varepsilon_j,a_j,d_{\tau j};Q_j).
\end{equation}
Here $\bvec c,\bvec d$ are given by \eqref{eq:dimensions}. The inner
sum ranges over $0\leq\bvec p,\bvec s\leq\bvec c$ with
$\varepsilon_j\geq0$ for all $j\in\mathcal T$; a nonexistent core
stratum contributes zero.

\begin{lemma}\label{lem:decrease}
If $(\bvec u,\bvec v)\neq(0,0)$, every core occurring in
\eqref{eq:recursion} satisfies $|\bvec c|<|\bvec n|$.
\end{lemma}
\begin{proof}
If $\bvec v\neq0$, use
$\bvec c=\bvec n-\bvec v-\bvec a$. If $\bvec v=0$, feasibility
gives $\bvec d=\bvec a-\bvec u\geq0$ and
$\bvec a\leq\bvec u$, hence $\bvec a=\bvec u\neq0$.
The same expression for $\bvec c$ again decreases total rank.
\end{proof}

The total count is $H_{0,0}$. It is recovered from positive socle
markings by the following identity.

\begin{lemma}\label{lem:zero-socle}
If $\bvec n\neq0$, then for every $0\leq\bvec v\leq\bvec n$,
\begin{equation}\label{eq:zero-socle}
H_{0,\bvec v}(\bvec n;Q)
=-\sum_{0\neq\bvec u\leq\bvec n}
\left(\prod_i(-1)^{u_i}Q_i^{\binom{u_i}{2}}\right)
H_{\bvec u,\bvec v}(\bvec n;Q).
\end{equation}
\end{lemma}
\begin{proof}
For a nonzero arrow-nilpotent representation $X$, take the last nonzero
term $J^rX$ of its radical filtration. It lies in $\soc X$, so the
socle rank vector $\bvec s$ is nonzero. Equation~\eqref{eq:qbinomial}
at each vertex gives
\[
\sum_{\bvec u\leq\bvec s}
\prod_i(-1)^{u_i}Q_i^{\binom{u_i}{2}}\gb{s_i}{u_i}{Q_i}
=\prod_i\prod_{h=0}^{s_i-1}(1-Q_i^h)=0.
\]
Multiply this identity for $X$ by its number of top markings of ranks
$\bvec v$ and sum over all $X$. The result is
\eqref{eq:zero-socle} after separating the $\bvec u=0$ term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counting}]
For rank zero there is one representation, with zero top and zero
socle. Set $R_0^{0,0}(T)=1$ and all other rank-zero counts equal to zero.
Assume that the result has been proved for smaller total rank.
For $\bvec u\neq0$, equation~\eqref{eq:recursion} involves only these
smaller ranks by Lemma~\ref{lem:decrease}. Its factors are Gaussian
polynomials, powers with nonnegative integer exponents, and the
polynomials of Lemma~\ref{lem:zero-product}, evaluated at $T^{\delta_i}$.
It therefore defines an element of $\Z[T]$ giving
$H_{\bvec u,\bvec v}(\bvec n;Q)$ on every permitted extension.
Lemma~\ref{lem:zero-socle} gives the remaining row, including
$H_{0,0}$, by operations in $\Z[T]$.

Apply \eqref{eq:gaussian-inverse} independently to the two families of
indices in \eqref{eq:moments}. This gives
\begin{align}\label{eq:joint-inverse}
R_{\bvec n}^{\bvec p,\bvec s}(Q)
={}&\sum_{\substack{\bvec u\geq\bvec s\\\bvec v\geq\bvec p}}
H_{\bvec u,\bvec v}(\bvec n;Q)\notag\\[-2pt]
&\quad\cdot\prod_i
(-1)^{u_i-s_i+v_i-p_i}
Q_i^{\binom{u_i-s_i}{2}+\binom{v_i-p_i}{2}}
\gb{u_i}{s_i}{Q_i}\gb{v_i}{p_i}{Q_i}.
\end{align}
Both index vectors are bounded by $\bvec n$. This formula defines the
required integer polynomial and agrees with the actual count over
every extension in the theorem.
\end{proof}

\begin{corollary}\label{cor:deformation-invariance}
For fixed vertex fields, dimensions $m_{ji}$, and partial translation $\tau$, the
polynomials in Theorem~\ref{thm:counting} are the same for every choice
of nondegenerate pairings and higher terms satisfying
\eqref{eq:paired}--\eqref{eq:relations}.
\end{corollary}
\begin{proof}
The initial value, \eqref{eq:marker-count}, \eqref{eq:residual-dimension},
\eqref{eq:lambda}, and all steps of the recursion depend only on these
data. Induction proves the assertion.
\end{proof}

\begin{corollary}\label{cor:motivic}
Suppose that $F_i=k$ for every vertex. Let
$\mathfrak R_{\bvec n}^{\bvec p,\bvec s}$ be the reduced variety of
arrow-nilpotent matrix representations with the indicated top and
socle dimensions. Then
\[
[\mathfrak R_{\bvec n}^{\bvec p,\bvec s}]
=R_{\bvec n}^{\bvec p,\bvec s}(\mathbb L)
\quad\text{in }K_0(\mathrm{Var}_k),\qquad
\mathbb L=[\mathbb A_k^1].
\]
\end{corollary}
\begin{proof}
For $N=\sum_i n_i>0$, the nilpotent locus is defined by the vanishing
of all length-$N$ path matrices. On this locus the relations are evaluated
modulo $J^N$, so they give finitely many polynomial equations. Fixing
the top and socle dimensions imposes fixed-rank conditions. These
equations and conditions define the reduced locally closed variety in
the statement. In rank zero it is a point when both prescribed vectors
are zero, and is empty otherwise.

The Grothendieck ring is generated by reduced finite-type $k$-varieties,
with the relation $[X]=[Z]+[X\setminus Z]$ for a closed subvariety $Z$;
multiplication is induced by products. Grassmannians and general linear
groups have classes $\gb nr{\mathbb L}$ and $\mathcal G_r(\mathbb L)$,
respectively. For Grassmannians, the hyperplane decomposition used in
Section~\ref{sec:elementary} is a closed Grassmannian and an affine
bundle of rank $n-r$ over the other Grassmannian; it gives the same
Gaussian recurrence. For $\GL_r$, after choosing $h$ independent
columns the next column lies in the complement of their rank-$h$
span subbundle of a trivial rank-$r$ bundle. This gives the factor
$\mathbb L^r-\mathbb L^h$ at each step.

The pairs of markings of fixed intersection dimension form successive
Grassmann bundles and an affine bundle as in Lemma~\ref{lem:markers}.
On a core stratum with fixed top and socle ranks, $f_j$ and $g_jK_j$
have constant rank. Their kernels and images, and the quotients
$\ker(g_jK_j)/\im f_j$, are vector bundles. The length-$\nu$ path equations
give $N_j^\nu=0$ as a matrix identity on the core locus, with $\nu$ as
in Lemma~\ref{lem:deformation}. Thus \eqref{eq:K-inverse} is a
polynomial inverse on the reduced core locus and gives an algebraic
change of boundary coordinates.

Stratify the pairs $x_j,y_j$ by the rank of $x_j$. Choosing its image,
kernel, and induced isomorphism gives Grassmann bundles and general
linear group bundles; choosing $y_j$ gives a vector bundle.
The lifts and extensions in \eqref{eq:paired-fibre} are affine bundles.
All these bundles are Zariski locally trivial: on an open cover the
relevant vector bundles and their short exact sequences can be split.
The changes of complements in \eqref{eq:decomposition} have the same
local description. Consequently \eqref{eq:recursion} holds for classes
after replacing $Q$ by $\mathbb L$.

For fixed socle dimension, \eqref{eq:qbinomial} gives the identical
zero-socle relation for these classes. The same integral Gaussian
inversion and the same rank-zero initial value therefore prove the
assertion by induction.
\end{proof}

\section{Auslander algebras and their relations}\label{alg:section}

Let \(A\) be a finite-dimensional representation-finite algebra over
\(k=\F_q\). In this section and the next, \(A\)-modules are right modules.
Choose representatives \(X_i\), \(i\in I\), of all indecomposable
\(A\)-modules, and put
\[
 G=\bigoplus_{i\in I}X_i,\qquad E=\End_A(G).
\]
Multiplication in \(E\) is composition, with the rightmost map applied
first. If \(e_i\) is the projection onto \(X_i\), followed by its inclusion
in \(G\), then
\begin{equation}\label{alg:conventions}
 e_jEe_i=\Hom_A(X_i,X_j),\qquad
 P_i=e_iE=\Hom_A(G,X_i).
\end{equation}
Thus \(P_i\) is a right projective \(E\)-module. For any \(A\)-module \(Y\),
write \(P_Y=\Hom_A(G,Y)\). Since \(Y\in\add G\), this is again projective.
Here \(\add G\) denotes the category of direct summands of finite direct
sums of \(G\).
The functor \(Y\mapsto P_Y\) identifies \(\add G\) with the category of
finitely generated projective right \(E\)-modules. For finite direct sums
of \(G\), full faithfulness is the equality of the corresponding matrix
spaces over \(E\); restricting to idempotent summands gives it on
\(\add G\). Every finitely generated projective is such a summand of a
finite sum of \(E=P_G\), which proves the asserted identification.

For indecomposable modules, the categorical radical consists of all
nonisomorphisms; on direct sums it is defined componentwise. Its square
is the space of sums of composites of two radical maps. We write
\[
 F_i=\End_A(X_i)/\rad\End_A(X_i)=\F_{q^{\delta_i}},\qquad
 B_{ji}=\Irr_A(X_i,X_j)
       =e_j(\rad E/\rad^2E)e_i.
\]
Finite division rings are fields. In particular,
\[
 E/\rad E=\prod_{i\in I}F_i=:S.
\]

\subsection{The tensor presentation and the relation bimodule}

Choose a \(k\)-algebra section \(F_i\hookrightarrow e_iEe_i\) for each
\(i\). Such sections exist by the Wedderburn--Malcev theorem, since
finite fields are separable over \(k\). Their product identifies \(S\)
with a subalgebra of \(E\) containing the chosen idempotents. The algebra
\(S^e=S\otimes_kS^{\mathrm{op}}\) is semisimple, so the map
\(\rad E\to\rad E/\rad^2E\) has an \(S\)-bimodule section. Put
\[
 B=\bigoplus_{i,j\in I}B_{ji},\qquad
 \mathfrak T=T_S(B),\qquad J=\bigoplus_{n\geq1}B^{\otimes_S n}.
\]
The two sections induce a homomorphism
\begin{equation}\label{alg:tensor}
 \pi:\mathfrak T\longrightarrow E.
\end{equation}
It is surjective: the selected lifts generate \(\rad E/\rad^2E\), and
successive multiplication shows that they generate each
\(\rad^rE/\rad^{r+1}E\). The radical is nilpotent, so these successive
quotients, together with \(S\), generate \(E\). If
\(\mathfrak a=\ker\pi\), then
\begin{equation}\label{alg:admissible}
 J^d\subseteq\mathfrak a\subseteq J^2
\end{equation}
for some \(d\). For the second inclusion, the selected degree-zero and
degree-one sections are injective in \(E/\rad^2E\).

Let \(\mathcal T\subseteq I\) be the set of indices of nonprojective
\(A\)-modules. For \(j\in\mathcal T\), choose an almost split sequence
\begin{equation}\label{alg:ar-sequence}
 0\longrightarrow X_{\tau j}\xrightarrow{\,f_j\,}
 Y_j\xrightarrow{\,g_j\,}X_j\longrightarrow0.
\end{equation}
An almost split sequence has an indecomposable left and right term;
every map to its right term which is not a retraction factors through
its right map, and dually for its left map. Its maps are minimal with
these properties. The existence and the basic properties used here are
the Auslander--Reiten theory of finite-dimensional algebras
\cite[Chapters IV--VI]{ARS}. The map \(\tau\) is a bijection from the
nonprojective indecomposables to the noninjective indecomposables.

Let \(S_j^E=P_j/P_j\rad E\). Applying \(\Hom_A(G,-)\) to
\eqref{alg:ar-sequence} gives
\begin{equation}\label{alg:right-resolution}
 0\longrightarrow P_{\tau j}\longrightarrow P_{Y_j}
 \longrightarrow P_j\longrightarrow S_j^E\longrightarrow0.
\end{equation}
Indeed, at every indecomposable summand \(X_i\) of \(G\), the image of
\(\Hom_A(X_i,Y_j)\to\Hom_A(X_i,X_j)\) is precisely the categorical
radical. The kernel is \(\Hom_A(X_i,X_{\tau j})\) by left exactness.
The two maps are minimal, since their components are radical maps and
the almost split maps are minimal. If \(X_j\) is projective, its radical
inclusion instead gives the minimal resolution
\begin{equation}\label{alg:projective-resolution}
 0\longrightarrow P_{\rad X_j}\longrightarrow P_j
 \longrightarrow S_j^E\longrightarrow0.
\end{equation}
To verify the last statement, a surjection onto the indecomposable
projective \(X_j\) splits. A map to \(X_j\) from an indecomposable
distinct from \(X_j\) therefore has image in the unique maximal
submodule \(\rad X_j\); the same is true of every noninvertible
endomorphism of \(X_j\).

The multiplication map
\[
 e_jB\otimes_SE\longrightarrow e_jE,\qquad
 b\otimes x\longmapsto\pi(b)x,
\]
is the first map in a minimal projective presentation of \(S_j^E\).
Its kernel can be read directly from \(\mathfrak a\). Every tensor of
positive length has a unique decomposition with its last arrow on the
left, so multiplication identifies \(J\) with \(B\otimes_S\mathfrak T\).
It identifies \(J\mathfrak a\) with \(B\otimes_S\mathfrak a\). Hence
\[
 J/J\mathfrak a\simeq B\otimes_SE.
\]
The map from this space to \(E\) has kernel
\(\mathfrak a/J\mathfrak a\). Write \(\Omega_E^2 S_j^E\) for the
kernel of the first projective map in a minimal resolution. Then
\begin{equation}\label{alg:relations-top}
 e_j\mathfrak a/e_jJ\mathfrak a
 \simeq\Omega_E^2 S_j^E,\qquad
 e_j\mathfrak a/e_j(J\mathfrak a+\mathfrak aJ)
 \simeq\topm_E\Omega_E^2 S_j^E.
\end{equation}
All these maps respect the left \(F_j\)-action.

It follows from \eqref{alg:right-resolution} and
\eqref{alg:projective-resolution} that the relation bimodule
\[
 \mathfrak a/(J\mathfrak a+\mathfrak aJ)
\]
has one component at \((j,\tau j)\) for each \(j\in\mathcal T\), and that
this component has right \(F_{\tau j}\)-dimension one.
For its left dimension, apply \(\Hom_A(-,G)\) to
\eqref{alg:ar-sequence}. Left almost splitness gives the minimal
resolution of the left simple at \(\tau j\):
\[
 0\longrightarrow \Hom_A(X_j,G)\longrightarrow\Hom_A(Y_j,G)
 \longrightarrow\Hom_A(X_{\tau j},G)
 \longrightarrow {}^ES_{\tau j}\longrightarrow0.
\]
The same relation calculation, with left and right interchanged,
shows that the component at \((j,\tau j)\) has left \(F_j\)-dimension
one. Hence \(\delta_j=\delta_{\tau j}\).

For a right generator \(\bar\rho_j\) of this component there is thus a
unique \(k\)-algebra isomorphism
\(\theta_j:F_j\to F_{\tau j}\) such that
\begin{equation}\label{alg:theta}
 z\bar\rho_j=\bar\rho_j\theta_j(z)\qquad(z\in F_j).
\end{equation}
The left action is faithful because \(F_j\) is a field, and the equal
dimensions make the resulting embedding into \(F_{\tau j}\) an
isomorphism. This is also the residue-field isomorphism of
\eqref{alg:ar-sequence}. Indeed, left multiplication by \(z\) on
\(e_jB\otimes_SE\) commutes with the map to \(P_j\). Its restriction
to the kernel, identified with \(P_{\tau j}\), is induced by an
endomorphism \(h_z\) of \(X_{\tau j}\). These three maps form the
endomorphism diagram of the almost split sequence. On the top of
the kernel, the relation calculation gives
\[
 z\bar\rho_j=\bar\rho_j\bar h_z.
\]
Comparison with \eqref{alg:theta} gives \(\bar h_z=\theta_j(z)\).
A change of the identification of the kernel conjugates \(\bar h_z\)
by a unit of \(F_{\tau j}\); this leaves it unchanged because that
field is commutative.

\subsection{The quadratic relations}

For each \(j\in\mathcal T\) and each \(i\), put
\[
 n_{ji}=\dim_{\mathrm{right}\,F_i}B_{ji},\qquad
 \delta_i n_{ji}=\delta_jm_{ji}=\ell_{ji}.
\]
Choose a right \(F_i\)-basis
\(b_{i1},\ldots,b_{in_{ji}}\) of \(B_{ji}\). Use the selected lifts
\(\pi(b_{i\ell})\) as the components of a map
\[
 g_j:\bigoplus_i X_i^{\,n_{ji}}\longrightarrow X_j.
\]
They are a basis of the top of the radical functor. Since the
categorical radical is nilpotent, Nakayama's lemma for \(E\)-modules
shows that the associated map onto \(\rad P_j\) is a projective cover.
Thus this \(g_j\) is a minimal right almost split map, and it may be
used in \eqref{alg:ar-sequence}. Write the corresponding components of
\(f_j\) as
\[
 v_{i\ell}:X_{\tau j}\longrightarrow X_i.
\]
Minimal left almost splitness shows that their classes form a left
\(F_i\)-basis of \(B_{i,\tau j}\).

The local Auslander--Reiten pairing identifies these two bases as
dual bases. We spell out its bimodule structure. Give
\[
 B_{ji}^{\vee}=\Hom_{\mathrm{right}\ F_i}(B_{ji},F_i)
\]
its left \(F_i\)-action on values and its right \(F_j\)-action
\((\varphi z)(b)=\varphi(zb)\). If \(b_{i\ell}^{\vee}\) is the dual
basis, the map
\begin{equation}\label{alg:local-pairing}
 B_{ji}^{\vee}\longrightarrow B_{i,\tau j},
 \qquad b_{i\ell}^{\vee}\longmapsto\bar v_{i\ell}
\end{equation}
is an isomorphism of left \(F_i\)-spaces. To check the other action,
write
\[
 zb_{i\ell}=\sum_m b_{im}a_{m\ell}(z),\qquad a_{m\ell}(z)\in F_i.
\]
The endomorphism diagram of the almost split sequence gives, in the
irreducible morphism space,
\[
 \sum_{\ell}a_{m\ell}(z)\bar v_{i\ell}
       =\bar v_{im}\theta_j(z).
\]
On the dual basis the same formula is
\[
 b_{im}^{\vee}z=\sum_{\ell}a_{m\ell}(z)b_{i\ell}^{\vee}.
\]
Therefore \eqref{alg:local-pairing} respects the right action when the
right \(F_{\tau j}\)-action is transported through \(\theta_j\). This
is the nondegenerate modulation pairing; see also
\cite[\S1.4]{CLMT}, where compositions are written from left to right.

Lift each \(v_{i\ell}\) to an element
\(V_{i\ell}\in e_iJe_{\tau j}\). Since \(g_jf_j=0\),
\[
 \rho_j^0=\sum_{i,\ell}b_{i\ell}V_{i\ell}\in
 e_j\mathfrak a e_{\tau j}.
\]
Under the first isomorphism in \eqref{alg:relations-top}, this relation
is the generator obtained from the inclusion
\(P_{\tau j}\to P_{Y_j}\). Its class generates the right
\(F_{\tau j}\)-line of minimal relations. The component of degree two
is
\begin{equation}\label{alg:quadratic}
 (\rho_j^0)_2=\sum_{i,\ell}b_{i\ell}\bar v_{i\ell}
             =\sum_{i,\ell}b_{i\ell}b_{i\ell}^{\vee}
             =\gamma_j,
\end{equation}
where the middle equality uses \eqref{alg:local-pairing}.

Since \(S^e\) is semisimple, the quotient map
\[
 \mathfrak a\longrightarrow
 \mathfrak a/(J\mathfrak a+\mathfrak aJ)
\]
has an \(S\)-bimodule section. Apply it to the class of \(\rho_j^0\)
and denote the lift by \(\rho_j\). Equations
\eqref{alg:theta} and \eqref{alg:admissible} give
\begin{equation}\label{alg:balanced-relations}
 \rho_j=\gamma_j+\rho_{j,\geq3},\qquad
 z\rho_j=\rho_j\theta_j(z),\qquad
 \rho_{j,\geq3}\in e_jJ^3e_{\tau j}.
\end{equation}
Indeed, the difference between the two lifts belongs to
\(J\mathfrak a+\mathfrak aJ\subseteq J^3\), so their quadratic
components agree. The sections used above are also described locally
in \cite[\S2.1]{CLMT}.

\subsection{The completed presentation}

Let \(\mathfrak l_0\) be the two-sided ideal of \(\mathfrak T\) generated by the
\(\rho_j\), and let \(\mathfrak l\) be its closure in the \(J\)-adic completion
\(\widehat{\mathfrak T}\). Since the classes of the \(\rho_j\) generate
the full relation bimodule,
\[
 \mathfrak a=\mathfrak l_0+J\mathfrak a+\mathfrak aJ.
\]
An induction on \(m\) yields
\[
 \mathfrak a\subseteq
 \mathfrak l_0+\sum_{a+b=m}J^a\mathfrak aJ^b
 \subseteq\mathfrak l_0+J^{m+2}.
\]
The first inclusion is obtained by substituting the preceding
identity into each remaining occurrence of \(\mathfrak a\);
terms containing \(\mathfrak l_0\) remain in \(\mathfrak l_0\). The second follows from
\(\mathfrak a\subseteq J^2\).
It follows that \(\mathfrak a\subseteq\mathfrak l\), because \(\mathfrak l\) is closed.
Conversely \(\mathfrak l_0\subseteq\mathfrak a\), so \(\mathfrak l\) is contained in the
closure of \(\mathfrak a\). Thus \(\mathfrak l=\overline{\mathfrak a}\).
The quotient \(E\) is finite dimensional and \(J^d\subseteq\mathfrak a\),
so completion leaves it unchanged. We have proved
\begin{equation}\label{alg:completed-presentation}
 E\simeq\widehat T_S(B)/
       \overline{(\rho_j\mid j\in\mathcal T)}.
\end{equation}

\begin{proposition}\label{alg:presentation}
The algebra \(E=\End_A(G)\) has a presentation of the form required
by Theorem~\ref{thm:counting}, with relation set \(\mathcal T\) and
translation \(\tau\). All finite-dimensional left \(E\)-modules are
arrow-nilpotent. Their joint top and socle strata have counting
polynomials in \(\Z[T]\) over every finite extension for which all
\(F_i\otimes_kK\) remain fields.
\end{proposition}

\begin{proof}
The map \(\tau\) is injective, the local bimodule isomorphisms are
\eqref{alg:local-pairing}, and the balanced relations are
\eqref{alg:balanced-relations}. These give all the hypotheses of
Theorem~\ref{thm:counting} through
\eqref{alg:completed-presentation}. The image of the arrow ideal in
\(E\) is \(\rad E\), which is nilpotent. Hence every finite-dimensional
\(E\)-module lies in the arrow-nilpotent locus counted there.

For a permitted extension \(K/k\), scalar extension of \(\pi\) gives
\[
 T_{S_K}(B_K)\twoheadrightarrow E_K,\qquad
 \ker\pi_K=\mathfrak a_K=\mathfrak a\otimes_kK,
\]
by flatness of \(K/k\) and compatibility with tensor powers. Write \(J_K\)
for its arrow ideal. The inclusions used above extend to
\[
 J_K^d\subseteq\mathfrak a_K,\qquad
 \mathfrak a_K\subseteq(\rho_{j,K}:j\in\mathcal T)+J_K^{m+2}
 \quad(m\geq0).
\]
Consequently the same closure argument presents \(E_K\) by the
base-changed relations in \(\widehat T_{S_K}(B_K)\).
The field isomorphisms, dual bimodule pairings and strict balancing
equalities are preserved by scalar extension. Thus the counts over
\(K\) in Theorem~\ref{thm:counting} count exactly the \(E_K\)-modules
in the proposition.
\end{proof}

Let \(e\) be the sum of the idempotents
corresponding to projective \(A\)-modules, and put
\begin{equation}\label{alg:stable-algebra}
 \Lambda=E/EeE.
\end{equation}
For \(i,j\in \mathcal T\),
\[
 e_j\Lambda e_i=\shom_A(X_i,X_j),
\]
where \(\shom_A\) denotes morphisms modulo those which factor through
projective \(A\)-modules. An \(E\)-module is a \(\Lambda\)-module
precisely when its vector spaces at the projective vertices vanish.
The residue field at a surviving vertex is still \(F_i\): an
invertible endomorphism of \(X_i\) factoring through a projective would
make \(X_i\) a direct summand of that projective.
Moreover,
\(\rad\Lambda=(\rad E+EeE)/EeE\), because the indicated ideal is
nilpotent and its quotient is the product of the surviving fields.
Thus the top and socle of a \(\Lambda\)-module agree with its top
and socle as an \(E\)-module.

\begin{corollary}\label{alg:right-counts}
For every dimension vector \(\bvec r\), top vector \(\bvec t\), and
socle vector \(\bvec s\), indexed by \(\mathcal T\), the number of right
\(\Lambda_K\)-module structures on fixed vertex spaces with these
vectors is given by a polynomial
\(\mathcal R_{\bvec r}^{\bvec t,\bvec s}(T)\in\Z[T]\), uniformly over
the extensions in Proposition~\ref{alg:presentation}.
\end{corollary}

\begin{proof}
Extend each of the three vectors to \(I\) by putting zero at the
projective vertices, and denote the extensions by tildes.
Finite-dimensional \(K\)-duality interchanges left and right modules
and interchanges top and socle. It preserves the dimensions over
\(F_i\otimes_kK\), since the \(K\)-dual of that field is one dimensional
over the field itself. Explicitly, choose a nonzero \(K\)-linear
functional \(\ell:F_{i,K}\to K\); the map
\[
 F_{i,K}\longrightarrow\Hom_K(F_{i,K},K),\qquad
 x\longmapsto\bigl(y\longmapsto\ell(xy)\bigr)
\]
is an \(F_{i,K}\)-linear isomorphism. It is injective because
multiplication by a nonzero \(x\) is bijective, and the two spaces have
the same \(K\)-dimension. Fixing these identifications gives a
bijection on matrix structures. In the notation of
Theorem~\ref{thm:counting}, the required polynomial is
\[
 \mathcal R_{\bvec r}^{\bvec t,\bvec s}(T)
 =R_{\widetilde{\bvec r}}^{\,\widetilde{\bvec s},
                              \widetilde{\bvec t}}(T).
\]
The statement also includes \(\mathcal T=\varnothing\), with the single
zero module and empty products.
\end{proof}

\section{Hall polynomials}\label{hall:section}

\subsection{Conservative scalar extension}

For \(A\)-modules \(X,Y\), write
\[
 h(X,Y)=\dim_k\Hom_A(X,Y),\qquad
 D_A=\operatorname{lcm}_{i\in I}\delta_i,
\]
with the least common multiple of the empty set equal to \(1\).
The tensor product of finite fields satisfies
\[
 \F_{q^a}\otimes_{\F_q}\F_{q^r}
 \simeq\prod_{\nu=1}^{\gcd(a,r)}\F_{q^{\operatorname{lcm}(a,r)}}.
\]
Indeed, the \(q^r\)-power Frobenius permutes the \(a\) conjugates of
a primitive element of \(\F_{q^a}/\F_q\) in \(\gcd(a,r)\) orbits, each
of length \(a/\gcd(a,r)\). These are the irreducible factors of its
minimal polynomial over \(\F_{q^r}\). Thus the tensor product is a
field exactly when \(\gcd(a,r)=1\). Hence \(K=\F_{q^r}\) is conservative for \(A\) exactly
when
\begin{equation}\label{hall:conservative}
 \gcd(r,D_A)=1.
\end{equation}
In this case \(F_{i,K}=F_i\otimes_kK\) has \(|K|^{\delta_i}\) elements.

\begin{lemma}\label{hall:base-change}
For a conservative finite extension \(K/k\), the modules
\((X_i)_K\), \(i\in I\), form a complete, nonrepeating list of the
indecomposable \(A_K\)-modules. Their projective and injective labels,
their almost split sequences, and their translation \(\tau\) are
preserved. Moreover,
\[
 \dim_K\Hom_{A_K}(X_K,Y_K)=h(X,Y).
\]
\end{lemma}

\begin{proof}
Hom spaces commute with field extension: with finite presentations of
\(X\) and \(Y\), both sides are the kernels of the same finite matrix
of \(k\)-linear equations, extended to \(K\). Thus
\(\End_{A_K}(G_K)\simeq E\otimes_kK\).
The ideal \((\rad E)\otimes_kK\) is nilpotent, and its quotient is
\[
 (E/\rad E)\otimes_kK=\prod_i F_{i,K},
\]
a semisimple algebra. It is therefore the radical of \(E\otimes_kK\).
Each corresponding primitive corner has a field as its semisimple
quotient, so \((X_i)_K\) is indecomposable. Different corners give
different simple modules; hence the modules \((X_i)_K\) are pairwise
nonisomorphic.

For completeness of the list, let \(V\) be an \(A_K\)-module.
Separability supplies an element
\(\sum_\nu a_\nu\otimes b_\nu\in K\otimes_kK\) satisfying
\[
 \sum_\nu a_\nu b_\nu=1,\qquad
 \sum_\nu ca_\nu\otimes b_\nu
 =\sum_\nu a_\nu\otimes b_\nu c\quad(c\in K).
\]
The multiplication map
\[
 K\otimes_k\operatorname{Res}_{A}^{A_K}V\longrightarrow V,
 \qquad c\otimes v\longmapsto cv,
\]
has the \(A_K\)-linear section
\[
 v\longmapsto\sum_\nu a_\nu\otimes b_\nu v.
\]
Thus \(V\) is a direct summand of the scalar extension of its
restriction. The restriction belongs to \(\add G\), so \(V\in\add G_K\).
Krull--Schmidt proves completeness.

Extension of scalars preserves projectives, and restriction of a
projective \(A_K\)-module is projective over \(A\), since \(A_K\) is
free as an \(A\)-module. The restriction of \((X_i)_K\) is a direct
sum of \([K:k]\) copies of \(X_i\). These facts prove that the
projective labels are unchanged. Applying finite-dimensional duality
gives the injective statement.

Finally, radical spaces between the summands of \(G\), and their
products, commute with extension because they are the corresponding
corners of \(\rad E\) and its powers. Tensoring
\eqref{alg:right-resolution} with \(K\) therefore preserves the
minimal projective cover of the radical of \(P_j\). The original
right almost split map remains a minimal right almost split map on
the complete list \((X_i)_K\); its kernel is \((X_{\tau j})_K\).
It follows that the base-changed sequence is almost split and
\(\tau_{A_K}((X_j)_K)\simeq(\tau_AX_j)_K\).
\end{proof}

\subsection{Extensions as maps from projectives to injectives}

Fix \(A\)-modules \(M,N\). Write
\[
 N=N_0\oplus I_N,
\]
where \(I_N\) is injective and \(N_0\) has no injective direct summand,
and put \(U=\tau^{-}N_0\), applying the inverse translation to each
indecomposable summand. Define right \(\Lambda\)-modules
\begin{equation}\label{hall:projective-injective}
 P_M^{\circ}=\shom_A(G,M),\qquad
 I_U=\cdual\shom_A(U,G),\qquad
 \cdual=\Hom_k(-,k).
\end{equation}
If \(m_i\) is the multiplicity of \(X_i\) in \(M\), for
\(i\in \mathcal T\), then \(P_M^{\circ}=\bigoplus_i(e_i\Lambda)^{m_i}\).
If \(u_i\) is the multiplicity of \(X_i\) in \(U\), then
\[
 I_U=\bigoplus_i\bigl(\cdual(\Lambda e_i)\bigr)^{u_i}.
\]
Consequently \(P_M^{\circ}\) is projective and \(I_U\) is injective.
Auslander--Reiten duality provides the natural isomorphism
\begin{equation}\label{hall:ar-duality}
 \Ext_A^1(-,N)
 \simeq\Ext_A^1(-,N_0)
 \simeq\cdual\shom_A(U,-);
\end{equation}
see \cite[Chapter IV]{ARS} and \cite[Theorem 1.1]{LZ}.
Here the stable Hom space is the quotient by maps through projectives.
In a module category this agrees with the quotient by projectively
trivial maps used in the functorial form of the duality
\cite[Lemma 2.2]{LZ}.

Evaluation on the additive generator identifies finite-dimensional
contravariant \(k\)-linear additive functors on the projectively stable
category with right
\(\Lambda\)-modules: evaluation on \(G^n\) is determined by evaluation
on \(G\), and evaluation on a summand is determined by its
idempotent. The Yoneda lemma, followed by
\eqref{hall:ar-duality}, therefore gives
\begin{equation}\label{hall:ext-hom}
 \Ext_A^1(M,N)\simeq\Hom_\Lambda(P_M^{\circ},I_U).
\end{equation}
More explicitly, an extension class \(\xi\) determines the natural
transformation
\[
 \shom_A(-,M)\longrightarrow\Ext_A^1(-,N),
 \qquad \bar f\longmapsto f^*\xi.
\]
A map factoring through a projective has zero pullback, so this is
well-defined on the indicated quotient. Naturality of
\eqref{hall:ar-duality} identifies its image at each \(X_i\) with the
corresponding component of the image of the map in
\eqref{hall:ext-hom}.

By Lemma~\ref{hall:base-change}, all multiplicities and labels in
\eqref{hall:projective-injective} are unchanged over conservative
extensions. The finite-dimensional dual also commutes with extension
of scalars:
\[
 (\cdual V)\otimes_kK\simeq\Hom_K(V\otimes_kK,K).
\]
Thus the same description applies over every such \(K\).

\subsection{Counting maps with a prescribed image vector}

Let \(K/k\) be conservative and put \(Q=|K|\). For a right
\(\Lambda_K\)-module \(D\), write
\[
 \underline{\dim}D=(\dim_{F_{i,K}}De_i)_{i\in\mathcal T},
 \qquad
 \bvec r=\underline{\dim}D,\quad
 \bvec t=\underline{\dim}\topm D,\quad
 \bvec s=\underline{\dim}\soc D.
\]
The number of epimorphisms \((P_M^{\circ})_K\to D\) is
\begin{equation}\label{hall:epimorphisms}
 \mathcal E_{\bvec m}(\bvec r,\bvec t;Q)
 =Q^{\sum_i\delta_i m_i(r_i-t_i)}
   \prod_i\prod_{\ell=0}^{t_i-1}
          (Q^{\delta_i m_i}-Q^{\delta_i\ell}).
\end{equation}
To prove this, use
\[
 \dim_K\Hom_{\Lambda_K}((P_M^{\circ})_K,D)
       =\sum_i\delta_i m_i r_i.
\]
Projectivity makes the map to
\(\Hom_{\Lambda_K}((P_M^{\circ})_K,\topm D)\) surjective, and its kernel has
dimension \(\sum_i\delta_i m_i(r_i-t_i)\).
An induced map on the top is a product of matrices of size
\(t_i\times m_i\) over \(F_{i,K}\). It is surjective exactly when
these matrices have full row rank. Nakayama's lemma says that the
original map is then surjective. This proves
\eqref{hall:epimorphisms}.

Likewise the number of monomorphisms \(D\to(I_U)_K\) is
\begin{equation}\label{hall:monomorphisms}
 \mathcal J_{\bvec u}(\bvec r,\bvec s;Q)
 =Q^{\sum_i\delta_i u_i(r_i-s_i)}
   \prod_i\prod_{\ell=0}^{s_i-1}
          (Q^{\delta_i u_i}-Q^{\delta_i\ell}).
\end{equation}
Indeed,
\(\dim_K\Hom_{\Lambda_K}(D,(I_U)_K)=\sum_i\delta_i u_i r_i\).
Injectivity of \((I_U)_K\) makes restriction to \(\soc D\) surjective
on Hom spaces. The restricted map lands in \(\soc(I_U)_K\).
Its injective choices are full column rank matrices of size
\(u_i\times s_i\), and each has the displayed number of extensions.
A nonzero submodule of the finite-length module \(D\) contains a
simple submodule. Therefore a map from \(D\) is injective exactly
when it is injective on \(\soc D\). The formulas include zero counts
when \(t_i>m_i\) or \(s_i>u_i\).

Set
\[
 \mathcal G_{\bvec r}(T)=
 \prod_{i\in \mathcal T}\mathcal G_{r_i}(T^{\delta_i}).
\]
For the action of the change-of-basis group on right module
structures on fixed vertex spaces, the orbit of \(D\) has size
\(\mathcal G_{\bvec r}(Q)/|\Aut_{\Lambda_K}D|\). Hence
\begin{equation}\label{hall:mass}
 \frac{\mathcal R_{\bvec r}^{\bvec t,\bvec s}(Q)}
      {\mathcal G_{\bvec r}(Q)}
 =
 \sum_{\substack{[D]\\
       \underline{\dim}D=\bvec r\\
       \underline{\dim}\topm D=\bvec t,\ 
       \underline{\dim}\soc D=\bvec s}}
       \frac{1}{|\Aut_{\Lambda_K}D|}.
\end{equation}
For a fixed model \(D\), \(\Aut_{\Lambda_K}D\) acts freely on pairs
\[
 (P_M^{\circ})_K\twoheadrightarrow D\hookrightarrow(I_U)_K
\]
by changing the middle identification. Two pairs have the same
composite exactly when they differ by this action. Combining
\eqref{hall:epimorphisms}--\eqref{hall:mass}, the number of maps
\((P_M^{\circ})_K\to(I_U)_K\) whose image has dimension vector \(\bvec r\) is
\begin{equation}\label{hall:image-count}
 \mathcal B_{M,N;\bvec r}(Q)=
 \frac{\displaystyle
    \sum_{0\leq\bvec t,\bvec s\leq\bvec r}
      \mathcal R_{\bvec r}^{\bvec t,\bvec s}(Q)
      \mathcal E_{\bvec m}(\bvec r,\bvec t;Q)
      \mathcal J_{\bvec u}(\bvec r,\bvec s;Q)}
      {\mathcal G_{\bvec r}(Q)}.
\end{equation}
Thus \(\mathcal B_{M,N;\bvec r}(T)\) is a rational function with
numerator in \(\Z[T]\) and monic denominator in \(\Z[T]\).

\begin{lemma}\label{hall:monic}
Let \(f,g\in\Z[T]\), with \(g\) monic. If \(f(Q)/g(Q)\) is defined
and integral on an unbounded set of positive integers \(Q\), then
\(g\) divides \(f\) in \(\Z[T]\).
\end{lemma}

\begin{proof}
Division by a monic polynomial gives \(f=gh+r\), with \(h,r\in\Z[T]\)
and \(\deg r<\deg g\). At the indicated integers, \(r(Q)/g(Q)\) is
an integer and tends to zero as \(Q\) tends to infinity. It is
therefore zero at all sufficiently large integers of that set.
The polynomial \(r\) has infinitely many roots, so \(r=0\).
\end{proof}

The conservative extensions of degrees \(1+mD_A\), \(m\geq0\), give
an unbounded set of values \(Q\). Equation~\eqref{hall:image-count}
is an actual count at each such value. Corollary~\ref{alg:right-counts}
and Lemma~\ref{hall:monic} imply
\begin{equation}\label{hall:image-polynomial}
 \mathcal B_{M,N;\bvec r}(T)\in\Z[T].
\end{equation}

\subsection{The image vector and the middle term}

For an extension
\[
 \xi:\quad 0\longrightarrow N\longrightarrow L'
              \longrightarrow M\longrightarrow0,
\]
let \(D_\xi\) be the image of its map in
\eqref{hall:ext-hom}. Applying \(\Hom_A(X_i,-)\) gives
\[
 0\longrightarrow\Hom_A(X_i,N)\longrightarrow\Hom_A(X_i,L')
 \longrightarrow\Hom_A(X_i,M)
 \xrightarrow{\partial_\xi}\Ext_A^1(X_i,N).
\]
The image of \(\partial_\xi\) is the \(i\)-th component of \(D_\xi\),
by the pullback description following \eqref{hall:ext-hom}. Thus
\begin{equation}\label{hall:defect}
 \delta_i\dim_{F_i}(D_\xi e_i)
 =h(X_i,M)+h(X_i,N)-h(X_i,L')\qquad(i\in \mathcal T).
\end{equation}
For a projective \(X_i\), the connecting map is zero and the
right-hand side is zero.

\begin{lemma}\label{hall:hom-vector}
The vector \(\bigl(h(X_i,L')\bigr)_{i\in I}\) determines the
isomorphism class of \(L'\).
\end{lemma}

\begin{proof}
Let \(H=(h(X_i,X_j))_{i,j\in I}\). In the free abelian group with
basis \([X_j]\), define
\[
 b_j=
 \begin{cases}
 [X_j]-[Y_j]+[X_{\tau j}],&j\in \mathcal T,\\
 [X_j]-[\rad X_j],&X_j\text{ projective}.
 \end{cases}
\]
Extend \(h(X_i,-)\) additively to this group.
For nonprojective \(X_j\), the almost split sequence and its radical
image give
\[
 h(X_i,b_j)
 =\dim_k\bigl(\Hom_A(X_i,X_j)/\rad_A(X_i,X_j)\bigr)
 =\delta_j\delta_{ij}.
\]
Here \(\delta_{ij}\) is the Kronecker delta.
For a projective \(X_j\), every nonisomorphism from an indecomposable
into \(X_j\) has image in \(\rad X_j\), as in
\eqref{alg:projective-resolution}. This gives the same equality.
If \(C\) is the integer matrix whose \(j\)-th column gives the
coefficients of \(b_j\), then
\[
 HC=\operatorname{diag}(\delta_i).
\]
The diagonal matrix is invertible over \(\Q\), so \(H\) is invertible
over \(\Q\). The vector in the statement equals \(H\) times the vector
of indecomposable multiplicities of \(L'\), proving the assertion.
\end{proof}

Now fix \(L\) as well as \(M,N\). The following equalities are
necessary for an extension with middle term \(L\):
\begin{equation}\label{hall:projective-tests}
 h(X_i,L)=h(X_i,M)+h(X_i,N)
 \quad\text{for every projective }X_i.
\end{equation}
If one fails, all the corresponding Hall numbers over conservative
extensions are zero. Otherwise put
\begin{equation}\label{hall:prescribed-vector}
 r_i=\frac{h(X_i,M)+h(X_i,N)-h(X_i,L)}{\delta_i}
       \qquad(i\in \mathcal T).
\end{equation}
These numbers are integers: the chosen section of \(F_i\) acts by
precomposition on each \(\Hom_A(X_i,Y)\), so \(h(X_i,Y)\) is divisible
by \(\delta_i\). If some \(r_i<0\), the Hall numbers are again zero.

Assume the tests hold and \(\bvec r\geq0\). Equations
\eqref{hall:defect} and \eqref{hall:projective-tests}, together with
Lemma~\ref{hall:hom-vector}, show that an extension has middle term
isomorphic to \(L\) if and only if its corresponding map in
\eqref{hall:ext-hom} has image vector \(\bvec r\).
Lemma~\ref{hall:base-change} gives the same statement after every
conservative extension. Therefore
\begin{equation}\label{hall:fixed-extension}
 \bigl|\Ext_{A_K}^1(M_K,N_K)_{L_K}\bigr|
       =\mathcal B_{M,N;\bvec r}(|K|),
\end{equation}
where the subscript \(L_K\) denotes the extension classes with that
middle isomorphism type.

\subsection{Automorphisms and Hall numbers}

For \(Z=\bigoplus_iX_i^{z_i}\), define
\begin{equation}\label{hall:automorphisms}
 a_Z(T)=
 T^{\,h(Z,Z)-\sum_i\delta_i z_i^2}
 \prod_i\mathcal G_{z_i}(T^{\delta_i}).
\end{equation}
The exponent is the dimension of \(\rad\End_A(Z)\), since
\[
 \End_A(Z)/\rad\End_A(Z)\simeq
 \prod_i\operatorname{Mat}_{z_i}(F_i).
\]
Units lift modulo a nilpotent ideal, and the kernel of the map on
units is \(1+\rad\End_A(Z)\). As a set this kernel is in bijection
with the radical itself. Hence \(a_Z\in\Z[T]\) is monic and
\[
 a_Z(|K|)=|\Aut_{A_K}(Z_K)|
\]
for every conservative \(K/k\).

We recall the extension-counting formula and its proof. Fix \(K\),
write \(Q=|K|\), and count exact sequences with the three modules
and their endpoint identifications fixed:
\[
 0\longrightarrow N_K\xrightarrow{i}L_K
   \xrightarrow{p}M_K\longrightarrow0.
\]
Choosing the image of \(i\), an isomorphism from \(N_K\) onto that
image, and an isomorphism of the quotient with \(M_K\), gives
\[
 F^{L_K}_{M_K,N_K}(K)\,a_N(Q)a_M(Q)
\]
sequences. The group \(\Aut_{A_K}(L_K)\) acts by
\((i,p)\mapsto(ui,pu^{-1})\); its orbits are precisely the elements
of \(\Ext_{A_K}^1(M_K,N_K)_{L_K}\).

For a fixed sequence, its stabilizer consists of the maps
\[
 1+i f p,\qquad f\in\Hom_{A_K}(M_K,N_K).
\]
Indeed, if \(ui=i\) and \(pu=p\), then \(p(u-1)=0\), so
\(u-1=ia\) for a map \(a:L_K\to N_K\). The equality
\((u-1)i=0\) gives \(ai=0\), hence \(a=fp\) for a unique \(f\).
Conversely every \(1+ifp\) stabilizes the sequence and is invertible,
with inverse \(1-ifp\), because \(pi=0\).
The stabilizer has \(Q^{h(M,N)}\) elements. Orbit--stabilizer gives
the Riedtmann formula \cite[\S2]{Hubery}:
\begin{equation}\label{hall:riedtmann}
 F^{L_K}_{M_K,N_K}(K)
 =
 \frac{\bigl|\Ext_{A_K}^1(M_K,N_K)_{L_K}\bigr|\,a_L(Q)}
      {a_M(Q)a_N(Q)Q^{h(M,N)}}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If an equality in \eqref{hall:projective-tests} fails or an integer in
\eqref{hall:prescribed-vector} is negative, take
\(\phi^L_{M,N}=0\). In the remaining case,
\eqref{hall:image-polynomial},
\eqref{hall:fixed-extension}, and \eqref{hall:riedtmann} express
the required Hall numbers as the values of
\[
 \frac{\mathcal B_{M,N;\bvec r}(T)a_L(T)}
      {a_M(T)a_N(T)T^{h(M,N)}}.
\]
The numerator has integer coefficients and the denominator is monic
with integer coefficients. Its values are integers for every
conservative finite extension. Applying Lemma~\ref{hall:monic} along
the unbounded set \(Q=q^{1+mD_A}\) proves that the displayed rational
function is a polynomial in \(\Z[T]\). This polynomial has the required
value on every conservative extension. The same unbounded set proves
uniqueness.
\end{proof}

\addtocontents{toc}{\protect\begingroup\protect\color{blue}}
\begingroup
\color{blue}
\section{Prompt and AI use}

\subsection{Total runtime}
GPT-6-Pro ran for 98 minutes and 46 seconds and generated the proof presented in this paper.

\subsection{Prompt}
The following prompt is translated from the original Chinese.

\begin{quote}
Give a new proof of the existence of Hall polynomials for algebras of finite representation type (Ringel). We have a proof on Hexagon. This time, use a genuinely different approach.

Focus on geometric methods. You may draw on cluster algebras, cluster categories, Donaldson--Thomas theory, combinatorics, geometric representation theory, algebraic geometry, and cohomology.

Work until midnight and stop on time. Do not set up a scheduled task. You may finish early if the problem is solved. Keep working on the hard parts and use and rotate subagents frequently. Every 30 minutes, reassess your approach, search for new literature, and look for new connections you can use.

Read all of the following carefully.
\begin{enumerate}[label=(\arabic*)]
\item Focus on closing the gaps. Use as many subagents as possible to work together, divide the work into specific assignments, and use computational plugins for large-scale computations. Rotate subagents frequently, for example after each assignment, to avoid confusion from accumulated context. You may use dozens or even hundreds of subagents.
\item Search broadly for recent developments and for results you can use. Check sources such as arXiv, aiXiv, Hexagon, and Zenodo. Scrutinize the results before relying on them.
\item If the research stalls, resist switching to work simply because it is easier to turn into a deliverable. Keep searching the literature widely for ways forward. Search early, search broadly, and consult many sources. Avoid tasks such as scope audits, audit addenda, evidence inventories, recovery guides, freeze receipts, assembling proof volumes, computing special cases, and looking for exclusion mechanisms.
\end{enumerate}

\begin{enumerate}[label=\arabic*.]
\item Search widely for literature in homological algebra, algebraic and geometric representation theory, and quiver representations. Consult work by the proposer and other researchers in related areas, including other branches of algebra and even analysis, for results that can be brought to bear. Scrutinize papers from 2026 before using them. Keep records of which results are useful or unhelpful and which are correct or incorrect.
\item Keep exploring routes toward a proof and toward a counterexample. Record the routes explored and the literature searches, whether they succeed or fail. Also record the outcomes of source reviews. Mark errors explicitly, keep clear records, archive them when appropriate, and refine the work.
\item Focus on general mechanisms and avoid investigations limited to special cases. In particular, correct course if you encounter any of the following.
\begin{enumerate}[label=\alph*.]
\item Repeated reformulations that leave the central difficulty unchanged.
\item A growing collection of special cases with no approach that generalizes.
\item New lemmas whose connection to the main goal is unclear.
\item The same proof gap recurring without a new basis for closing it.
\end{enumerate}
\item Every 20 minutes, look for new papers and new approaches. Record them as required in items 1 and 2.
\item Update the progress records periodically to prevent data loss, and avoid using too much memory in the library.
\end{enumerate}

Submit one organized ZIP archive at the end. Leave \texttt{total} out of the names of interim progress files. Name the final archive by appending \texttt{total} to the problem name.
\end{quote}

\subsection{Verification}
The proof presented in this paper was reviewed using
\href{https://github.com/OSVerify/Rethlas-OSV}{Rethlas-OSV}.

\begin{itemize}
\item Rethlas: H.~Ju et al., \emph{Automated Conjecture Resolution with Formal Verification}, \href{https://arxiv.org/abs/2604.03789}{arXiv:2604.03789} (2026).
\item OSVerify: F.~Nie, H.~Ye, S.~Liu, Z.~Wang, S.~Ermon, and J.~Zou, \emph{One-Sided Verification Under Limited Expert Review}, \href{https://arxiv.org/abs/2610.18089}{arXiv:2610.18089} (2026).
\item Rethlas-OSV: OSVerify contributors, \emph{Rethlas-OSV}, \href{https://github.com/OSVerify/Rethlas-OSV}{software repository}.
\end{itemize}

\endgroup
\addtocontents{toc}{\protect\endgroup}

\end{document}